%% file: JCTA_paper.tex
\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,booktabs,longtable,hyperref}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{question}[theorem]{Question}\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\sat}{\operatorname{sat}^*(n,2C_2)}\newcommand{\C}{\mathcal C}\newcommand{\F}{\mathcal F}\newcommand{\A}{\mathcal A}\newcommand{\G}{\mathcal G}
\title[Induced saturation of $2C_2$]{Induced saturation of $2C_2$ in the Boolean lattice: an improved lower bound and exact values up to dimension 10}
\author{Shivam Prasad Raut}
\address{Kathmandu Model College, Nepal}
\email{shivamraut421@gmail.com}
\date{\today}
\begin{document}
\emergencystretch=1em
\begin{abstract}
Keszegh et al.\ proved $\sat\le 2n$, and Martin and Veldt proved $\sat\ge\lceil(3n+1)/2\rceil$ and verified $\sat=2n$ for $n\le6$. We prove $\sat\ge\lceil(3n+2)/2\rceil$ for every $n\ge3$, which improves the lower bound by one for all odd $n$. We also show by exhaustive computer search that $\sat=2n$ for $7\le n\le10$. Finally, we give two families of size $2n$ for every $n\ge7$ with no off-chain shackle, one whose off-chain part is an antichain and one where it is not.
\end{abstract}
\maketitle

\section{Introduction}
\subsection{Saturation in posets}
A classical saturation problem asks for the smallest object that avoids a given structure but acquires it on the addition of anything new; for graphs this goes back to Erd\H{o}s, Hajnal and Moon \cite{EHM}. For set systems, Gerbner et al.\ \cite{GKLPPP} initiated the study of saturation for chains in the Boolean lattice, and Morrison, Noel and Scott \cite{MNS} improved the bounds. The \emph{induced} version was introduced by Ferrara et al.\ \cite{FKKMRSS}. A family $\F\subseteq 2^{[n]}$ is \emph{induced-$P$-saturated} if it contains no induced copy of the poset $P$ but $\F\cup\{X\}$ contains one for every $X\notin\F$, and $\operatorname{sat}^*(n,P)$ is the minimum size of such a family.

A central phenomenon is a dichotomy: $\operatorname{sat}^*(n,P)$ is either bounded or at least $\log_2 n$ \cite{KLMPP}. It is conjectured in \cite{KLMPP} that $\log_2 n$ can be replaced by $n+1$, and Freschi et al.\ \cite{FPST} raised the general bound to order $\sqrt n$. From above, Bastide et al.\ \cite{BGIJ} showed that $\operatorname{sat}^*(n,P)$ grows at most polynomially. Sharper results are known for particular posets, including the butterfly \cite{Ivan,KLMPP}, the diamond \cite{MSW}, antichains \cite{BGJJ} and complete bipartite posets \cite{Liu}.

\subsection{The poset \texorpdfstring{$2C_2$}{2C2}}
The poset $2C_2$ consists of two disjoint $2$-chains with no other comparabilities. Keszegh et al.\ \cite{KLMPP} proved $n+2\le\sat\le 2n$. Their key structural fact is that every induced-$2C_2$-saturated family contains a maximal chain. Martin and Veldt \cite{MV} counted the sets needed to block the \emph{shackles}, the sets closest to that chain, and obtained $\sat\ge\lceil(3n+1)/2\rceil$. They also verified $\sat=2n$ for $n\le6$ and conjectured equality for all $n$.

\subsection{Results}
\begin{theorem}\label{lower} For every $n\ge3$, $\sat\ge\lceil(3n+2)/2\rceil$.\end{theorem}
\begin{theorem}\label{main} For $3\le n\le 10$, $\sat=2n$.\end{theorem}
Theorem~\ref{lower} is proved by hand in Section~\ref{sec:lower}. It refines the count of \cite{MV}: each off-chain set can help block at most four shackles, and two of the available places are always lost at the two ends of the chain. In Theorem~\ref{main} the cases $n\le6$ are due to \cite{MV}; the cases $7\le n\le10$ are computer-assisted (Sections~\ref{sec:search} and~\ref{sec:verify}). Section~\ref{sec:fam} gives families attaining $2n$, and Section~\ref{sec:further} contains further results and open problems.

\section{Preliminaries}
Let $C_i=\{1,\dots,i\}$, $C_0=\emptyset$ and $\C=\{C_0,\dots,C_n\}$. We write $X\sim Y$ if $X\ne Y$ are comparable and $X\parallel Y$ if they are incomparable. A copy of $2C_2$ is written $\{X,Y\},\{Z,T\}$, where $X\sim Y$, $Z\sim T$ and all four cross pairs are incomparable. Small sets are written as digit strings. The \emph{shackles} are $S_i=C_{i-1}\cup\{i+1\}$, $1\le i\le n-1$. Note that $S_i\parallel C_i$, that $S_i\sim C_j$ for $j\ne i$, and that $S_a\subset S_b$ if and only if $b\ge a+2$. Members of a family outside $\C$ are \emph{off-chain}.

\subsection{The maximal chain}
The following is \cite[Theorem 3.11]{KLMPP}; see also \cite[Theorem 3]{MV}. We include a proof.
\begin{lemma}\label{chain} Every induced-$2C_2$-saturated family $\F\subseteq2^{[n]}$ contains a maximal chain.\end{lemma}
\begin{proof}
For $F\in\F$ let $D(F)=\{G\in\F:G\subsetneq F\}$. These sets are totally ordered by inclusion: if $G\in D(F)\setminus D(F')$ and $G'\in D(F')\setminus D(F)$, then $\{G,F\},\{G',F'\}$ is a copy of $2C_2$. The sets $\emptyset$ and $[n]$ lie in $\F$, as they are comparable with every other set. List $\F$ as $F_1=[n],F_2,\dots,F_m=\emptyset$ so that $D(F_1)\supseteq D(F_2)\supseteq\dots\supseteq D(F_m)$, and let $G_j=F_1\cap\dots\cap F_j$. Then $G_1=[n]$ and $G_m=\emptyset$.

We claim that $\F$ contains every $X$ with $G_{j+1}\subseteq X\subsetneq G_j$. Otherwise $\F\cup\{X\}$ has a copy $\{X,Y\},\{A,B\}$ with $A\subset B$. Let $B=F_l$. If $l\le j$ then $X\subset G_j\subseteq B$, impossible. If $l\ge j+1$ then $A\in D(F_l)\subseteq D(F_i)$ for all $i\le j+1$, so $A\subseteq G_{j+1}\subseteq X$, also impossible. Consequently, whenever $G_{j+1}\ne G_j$, every set of the interval $[G_{j+1},G_j)$ lies in $\F$. Together with $[n]$ these intervals contain a maximal chain.
\end{proof}
Since a permutation of $[n]$ preserves inclusion, we may always assume $\C\subseteq\F$.

\subsection{Coordinates of an off-chain set}
For $X\notin\C$ let $p(X)=\max\{j:C_j\subseteq X\}$ and $q(X)=\min\{j:X\subseteq C_j\}$. Then $C_i\parallel X$ exactly when $p(X)<i<q(X)$; we write $J(X)$ for this set of indices. We have $p(X)+1\notin X$, $q(X)\in X$ and $q(X)\ge p(X)+2$, with equality if and only if $X=S_{p(X)+1}$.

The map $\sigma(X)=[n]\setminus\{n+1-i:i\in X\}$ reverses inclusion and satisfies $\sigma(C_i)=C_{n-i}$, $\sigma(S_i)=S_{n-i}$, $p(\sigma X)=n-q(X)$ and $q(\sigma X)=n-p(X)$. As $2C_2$ is self-dual, $\sigma$ maps saturated families containing $\C$ to saturated families containing $\C$.

\section{The lower bound}\label{sec:lower}
Throughout this section $\F\supseteq\C$ is induced-$2C_2$-free and saturated. A \emph{witness} for a missing shackle $S_i$ is a copy of $2C_2$ in $\F\cup\{S_i\}$; it has the form $\{S_i,W\},\{A,B\}$ with $A\subset B$. Since $C_i$ is the only chain set incomparable with $S_i$, and chain sets are pairwise comparable, at most one of $W,A,B$ lies in $\C$. So every witness uses at least two off-chain sets.

We first record two facts. (a) If $A\subset B$ are off-chain members of $\F$, then $|J(A)\cap J(B)|\le1$: distinct $t<u$ in the intersection give the copy $\{C_t,C_u\},\{A,B\}$. (b) Let $X$ be off-chain. If $X\sim S_i$ and $i\in J(X)$, then $S_i\subset X$ implies $p(X)=i-1$, and $X\subset S_i$ implies $q(X)=i+1$. If $X\parallel S_i$ and $X\sim C_i$, then $C_i\subset X$ implies $p(X)=i$, and $X\subset C_i$ implies $q(X)=i$.

\begin{lemma}\label{roles} Let $Y$ be an off-chain member of some witness for $S_i$. Then $\F$ satisfies at least one of the following.
\begin{enumerate}
\item[(W)] There is a witness $\{S_i,Y\},\{C_i,Z\}$. Then $S_i\subset Y$ and $i=p(Y)+1$, or $Y\subset S_i$ and $i=q(Y)-1$.
\item[(Z)] There is a witness $\{S_i,W\},\{C_i,Y\}$. Then $i=p(Y)$ or $i=q(Y)$.
\item[(A)] There is $B\in\F$ with $Y\subset B$, $J(Y)\cap J(B)=\{j\}$, $Y\subseteq S_j\subseteq B$, $j=i\pm1$ and $q(Y)=j+1$. Hence $i\in\{q(Y)-2,\,q(Y)\}$.
\item[(B)] There is $A\in\F$ with $A\subset Y$, $J(A)\cap J(Y)=\{j\}$, $A\subseteq S_j\subseteq Y$, $j=i\pm1$ and $p(Y)=j-1$. Hence $i\in\{p(Y),\,p(Y)+2\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Take a witness $\{S_i,W\},\{A,B\}$. If one of $A,B$ is $C_i$ and the other is $Z$, then $W\parallel C_i$, so $W$ is off-chain and $i\in J(W)$; the set $W$ is in case (W) and $Z$ in case (Z) by (b).

Now let $A\subset B$ be off-chain. First suppose $q(A)\le p(B)$. Then $A\subset C_j\subset B$ for $q(A)\le j\le p(B)$. If $j\ne i$ then $C_j\sim S_i$, which forces $A\subset S_i$ or $S_i\subset B$. Hence $q(A)=p(B)=i$. If $W$ were comparable with $C_i$, it would be comparable with $A$ or with $B$. So $W\parallel C_i$, and both $\{S_i,W\},\{A,C_i\}$ and $\{S_i,W\},\{C_i,B\}$ are witnesses. Thus $W$ is in case (W) and $A,B$ are in case (Z).

Next suppose $q(A)>p(B)$. Since $q(A)\in A\subset B$ and $p(B)+1\notin B$, we have $q(A)\ne p(B)+1$. Since $p(A)\le p(B)$ and $q(A)\le q(B)$, the set $J(A)\cap J(B)$ consists of the integers strictly between $p(B)$ and $q(A)$. By (a) it is a single point $j$, with $p(B)=j-1$ and $q(A)=j+1$. As $C_{j-1}\subseteq B$ and $C_j\not\subseteq B$, we get $j\notin B$, so $j\notin A$. Hence $A\subseteq C_{j+1}\setminus\{j\}=S_j$, and $S_j\subseteq B$ since $j+1\in A$. Now $S_i\parallel A,B$. This excludes $j=i$, and also $|i-j|\ge2$, as then $S_i$ and $S_j$ are comparable. So $j=i\pm1$, giving cases (A) and (B) for $A$ and $B$.

It remains to treat $W$ when it is off-chain. Let $Z=B$ if $j=i+1$ and $Z=A$ if $j=i-1$; in both cases $Z\sim C_i$, $Z\parallel S_i$ and $Z\parallel W$. If $W\parallel C_i$, then $\{S_i,W\},\{C_i,Z\}$ is a witness and $W$ is in case (W). Suppose $W\sim C_i$. If $j=i+1$, then $C_i\subset B$ and $W\parallel B$ give $C_i\subset W$; so $i\in W$, which rules out $W\subset S_i$; hence $S_i\subset W$ and $C_{i+1}=C_j\subset W$. If $j=i-1$, then $A\subset C_i$ and $W\parallel A$ give $W\subset C_i$; this rules out $S_i\subset W$; hence $W\subset S_i\cap C_i=C_j$. In both cases $\{C_j,W\},\{A,B\}$ is a copy of $2C_2$ inside $\F$, because $j\in J(A)\cap J(B)$. This is impossible.
\end{proof}

\begin{lemma}\label{four} For an off-chain $Y\in\F$ let $I(Y)$ be the set of $i$ such that $Y$ lies in a witness for $S_i\notin\F$. Then $|I(Y)|\le4$, and $|I(Y)|\le2$ if $Y$ is a shackle. Moreover, the bound drops by one if $p(Y)=0$, and by one if $q(Y)=n$.
\end{lemma}
\begin{proof}
Let $p=p(Y)$ and $q=q(Y)$. If $Y=S_k$, then (W) would force $i=k$, which is excluded as $S_k\in\F$. Cases (Z), (A), (B) give only $i=k\pm1$. So $I(Y)\subseteq\{k-1,k+1\}\cap[1,n-1]$, which proves the claim for shackles.

In general, attach to the \emph{lower end} the values $i=p$ (from (Z) or (B)), $i=p+1$ (from (W) with $S_i\subset Y$) and $i=p+2$ (from (B)), and to the \emph{upper end} the values $q$, $q-1$ and $q-2$ from the remaining cases. We claim that the lower end cannot use both $p+1$ by (W) and $p+2$ by (B). Suppose it does. By (W) there is an off-chain $Z\in\F$ with $Z\sim C_{p+1}$, $Z\parallel S_{p+1}$ and $Z\parallel Y$. By (B) there is $A\subset Y$ with $A\subseteq S_{p+1}$ and $p+1\in J(A)$. If $Z\subset A$ then $Z\subset Y$, which is false. If $A\subset Z$, then $Z\not\subset C_{p+1}$ (else $A\subset C_{p+1}$), so $C_{p+1}\subset Z$; by (b), $p(Z)=p+1$, so $p+2\notin Z$. But $A\subseteq S_{p+1}$ and $A\not\subseteq C_{p+1}$ give $p+2\in A$. Hence $Z\parallel A$, and then $\{C_{p+1},Z\},\{A,Y\}$ is a copy of $2C_2$ in $\F$, a contradiction.

So the lower end contributes at most two values, one of them equal to $p$. The involution $\sigma$ exchanges the two ends, so the upper end also contributes at most two, one equal to $q$. Hence $|I(Y)|\le4$. There is no $S_0$ or $S_n$, so one value is lost when $p=0$ and one when $q=n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lower}]
Let $\F$ be saturated; by Lemma~\ref{chain} we may assume $\C\subseteq\F$. Let $k$ be the number of off-chain members and $s$ the number of shackles among them.

Some off-chain $a\in\F$ has $p(a)=0$, that is, $1\notin a$. Indeed, let $X=[n]\setminus\{1\}$, which is off-chain. If $X\in\F$ take $a=X$. Otherwise there is $W\in\F\setminus\{\emptyset,[n]\}$ comparable with $X$ and lying in a copy with it. $W\supset X$ would mean $W=[n]$, so $W\subset X$, and we take $a=W$. Dually, if $\{n\}\in\F$ take $b=\{n\}$; otherwise the witness for adding $\{n\}$ gives an off-chain $b\in\F$ with $b\supset\{n\}$, hence $q(b)=n$.

Each of the $n-1-s$ missing shackles has a witness with at least two off-chain members. By Lemma~\ref{four},
\[2(n-1-s)\le\sum_{Y}|I(Y)|\le 4(k-s)+2s-2 .\]
The final $-2$ comes from $a$ and $b$; if $a=b$, then $p(a)=0$, $q(a)=n\ge3$, so $a$ is not a shackle and loses two. Hence $2n-2\le 4k-2$, so $k\ge n/2$ and $|\F|\ge n+1+\lceil n/2\rceil$.
\end{proof}

\begin{remark} Martin and Veldt \cite{MV} already proved that an off-chain set witnesses at most four shackles, and at most two if it is a shackle; this gives $k\ge\lceil(n-1)/2\rceil$. Lemmas~\ref{roles} and~\ref{four} give a self-contained proof of those bounds. The new ingredient in Theorem~\ref{lower} is the existence of the sets $a$ and $b$ and the two places they lose.\end{remark}

\section{The exhaustive search}\label{sec:search}
The upper bound $\sat\le2n$ is given by $\C\cup\{\{2\},\dots,\{n\}\}$ \cite[Proposition 3.9]{KLMPP}. By Lemma~\ref{chain}, Theorem~\ref{main} follows once we show that no saturated family consists of $\C$ and at most $b=n-2$ off-chain sets.

\subsection{Covering}
\begin{lemma} Let $\F$ be induced-$2C_2$-free and $T\subseteq\F$ with $|T|=3$. If $T\cup\{X\}$ induces $2C_2$, then $T$ has exactly one comparable pair $u\subset v$, and with $c$ the third member, the sets $X$ that do so are those comparable with $c$ and incomparable with $u$ and $v$.\end{lemma}
\begin{proof} The comparability graph of $T\cup\{X\}$ is a matching with two edges. Deleting $X$ leaves one edge on $T$, so $X$ is joined to the remaining vertex $c$ only.\end{proof}
Say $X$ is \emph{covered} by $\F$ if such a triple exists. Then a free $\F$ is saturated exactly when every set outside $\F$ is covered, and a set can be added keeping freeness exactly when it is not covered. For each off-chain $X$ let $\mathcal R(X)$ be the inclusion-minimal sets $R$ of off-chain sets such that some triple $T\subseteq\C\cup R$ with $T\setminus\C=R$ covers $X$. Each $R\in\mathcal R(X)$ has one, two or three elements.

\subsection{Data structures}
A family on $n\le10$ points, the covered sets and the excluded sets are bit vectors of length $2^n$. For each $X$ the list $\mathcal R(X)$ is computed once. Adding $v$ to $\F$ updates the covered vector: for each pair $a,b\in\F$ such that $\{v,a,b\}$ has exactly one comparable pair $u\subset w$ with third member $c$, we add all sets comparable with $c$ and incomparable with $u,w$.

\subsection{The algorithm}
A node is a pair $(\F,E)$: a free family $\F\supseteq\C$ with at most $b$ off-chain sets and a set $E$ of excluded sets. A \emph{solution below} it is a saturated $\G\supseteq\F$ with $\G\cap E=\emptyset$ and at most $b$ off-chain sets.
\begin{enumerate}
\item If every off-chain set is in $\F$ or covered, report $\F$ and stop.
\item If $\F$ already has $b$ off-chain sets, return.
\item Choose an uncovered off-chain $X\notin\F$. (The program takes, among the first $24$ uncovered sets in a fixed order, one with fewest options.)
\item The options are $\{X\}$, if $X\notin E$, and the sets $R\setminus\F$, $R\in\mathcal R(X)$. Discard an option if it meets $E$, would exceed the budget, or cannot be added one set at a time while staying free. Order them by size.
\item For each option $O$ in turn, search the child $(\F\cup O,E)$. If $|O|=1$, afterwards add its element to $E$ for the later options of this node; at the root add its image under $\sigma$ as well.
\end{enumerate}

\begin{theorem}\label{search} The algorithm terminates, and it reports a family if and only if a saturated family containing $\C$ with at most $b$ off-chain sets exists.\end{theorem}
\begin{proof}
Every child has strictly more off-chain sets than its parent, so the depth is at most $b$, and branching is finite. A reported family is saturated by step 1. For the converse we first show: (*) if a non-root node has a solution $\G$ below it, its search reports a family. If $\F$ is saturated this is step 1. Otherwise $\G\ne\F$, as $\G$ is saturated, so $\F$ has fewer than $b$ off-chain sets. If $X\in\G$ then $\{X\}$ is an option. If $X\notin\G$ then $X$ is covered by a triple of $\G$ whose off-chain part contains some $R\in\mathcal R(X)$; this is why minimal sets suffice. So some option lies in $\G$, and it is not discarded. Let $O$ be the first such option. Each set added to $E$ before $O$ came from an earlier one-set option, not contained in $\G$. So $\G$ is a solution below the child of $O$, and we use induction on the depth remaining.

At the root let $o_1,o_2,\dots$ be the options and suppose a solution $\G$ exists. If $\C$ is saturated we are done. Otherwise, as above, $\G$ contains some option; take the least $i$ such that $o_i$ is contained in $\G$ or in $\sigma(\G)$, and let $\G'$ be that family. The sets excluded before $o_i$ are $v$ and $\sigma(v)$ for earlier one-set options $\{v\}$. If $\G'$ contained one of them, then $\G'$ or $\sigma(\G')$ would contain $\{v\}$, contradicting the choice of $i$. So $\G'$ is a solution below the child of $o_i$, and (*) applies.
\end{proof}

\subsection{Parallel runs}
For $n=10$ every job traverses the root and its children identically, including all exclusions. The nodes at the next level are numbered in this deterministic order, and job $j$ descends only into those with number congruent to $j$ modulo $3000$. Hence the jobs together visit the whole sequential search tree. A job writes its completion line only after finishing its part, and the final answer ``none'' is printed only if all $3000$ are present.

\subsection{Results}
\begin{center}\begin{tabular}{cccc}\toprule $n$ & budget $n-2$ & minimal requirements $\sum_X|\mathcal R(X)|$ & family within budget\\\midrule
6&4&10{,}369&none\\7&5&76{,}372&none\\8&6&534{,}027&none\\9&7&3{,}600{,}626&none\\10&8&23{,}638{,}053&none\\\bottomrule\end{tabular}\end{center}
As a control, a family is found when the budget is $n-1$, for each $n$ in the table. The $n=10$ run used $3000$ jobs, all of which completed, visiting $13{,}164{,}242{,}428$ nodes, on an 8-core laptop (Fedora 44, g++ 16.2.1, options \texttt{-O3 -march=native}). The solver uses no randomness. By Theorem~\ref{search} this proves Theorem~\ref{main}.

\section{Verification and certificates}\label{sec:verify}
\subsection{A second method}
We encoded the lower bound as a satisfiability problem, in a separate Python program working from the definitions. There is a variable $x_v$ for each off-chain set and $y_R$ for each minimal requirement $R$ with $|R|\ge2$. The clauses say: $y_R\to x_v$ for $v\in R$; for each off-chain $X$, either $x_X$ or $X$ is covered by some $R\in\mathcal R(X)$; for each such $R$, not all of $R\cup\{X\}$ are chosen (every induced copy in a family containing $\C$ contains such a set, so this gives freeness); and $\sum x_v\le b$, by a sequential counter \cite{Sinz}. A model is exactly a saturated family within budget. The formula was built and solved with PySAT \cite{PySAT} and CaDiCaL 1.5.3. It is unsatisfiable for $b=n-2$, $n=6,7,8,9$, and satisfiable for $b=n-1$, $n=6,7$. For $n=9$ it has $3{,}686{,}121$ clauses and took $9926$ seconds (python-sat 1.9.dev27).

\subsection{Proof certificates}
For $n=6,7,8$ the same formulas were solved by a stand-alone build of CaDiCaL 1.5.3 producing DRAT proofs, and each proof was verified by the independent checker \texttt{drat-trim} \cite{drat}:
\begin{center}\begin{tabular}{crrl}\toprule $n$&clauses&proof size (bytes)&verdict\\\midrule 6&11{,}776&467{,}609&verified\\7&81{,}791&12{,}976{,}934&verified\\8&555{,}350&179{,}553{,}815&verified\\\bottomrule\end{tabular}\end{center}
File checksums are in the ancillary file \texttt{certificates.log}. The proofs are regenerated by the script \texttt{certify.sh}.

\subsection{What is and is not independently verified}
\begin{center}\begin{tabular}{lll}\toprule Statement&Primary evidence&Independent evidence\\\midrule
Theorem~\ref{lower}&proof by hand&local bounds tested, $n\le7$\\
$n\le 6$ in Theorem~\ref{main}&\cite{MV}&search, SAT, DRAT ($n=6$)\\
$n=7,8$&search&SAT and DRAT certificate\\
$n=9$&search&SAT (no checked proof)\\
$n=10$&search&\textbf{none}\\\bottomrule\end{tabular}\end{center}
The lower bound for $n=10$ therefore rests on one exhaustive search by one implementation. A certificate or a second implementation for $n=10$ would be a worthwhile contribution. The DRAT certificates check the unsatisfiability of the formulas, not the correctness of the encoding, which rests on the argument above.

As a test of Lemma~\ref{four}, for every $n\le7$ and every off-chain $Y$ a program (\texttt{role\_check.py}) computed the largest number of shackles that $Y$ can witness simultaneously in a free family containing $\C$. No value exceeded the bound of the lemma.

\section{Families of size \texorpdfstring{$2n$}{2n} without off-chain shackles}\label{sec:fam}
Martin and Veldt observed that in their examples of size $2n$ with $n\le6$ and no off-chain shackle the off-chain part is an antichain, and suspected that this may fail for larger $n$ \cite{MV}. Let
\[Q_0=\{234,123567,1345,12457,347,46\},\qquad Q_2=\{23,134,35,12456,57,123467\},\]
and for $n\ge7$ let $\F_n(Q)=\C\cup Q\cup\{\{j\}:8\le j\le n\}$.
\begin{theorem}\label{fam} For $n\ge7$, $\F_n(Q_0)$ and $\F_n(Q_2)$ are induced-$2C_2$-saturated of size $2n$ with no off-chain shackle. The off-chain part of $\F_n(Q_0)$ is an antichain; that of $\F_n(Q_2)$ has exactly two comparable pairs, $23\subset123467$ and $134\subset123467$.\end{theorem}
\begin{proof}
Size, shackles and comparabilities are checked directly; the added singletons are incomparable with all of $Q$.

\emph{Freeness.} A copy uses at most two chain sets. With two, $C_i$ and $C_k$, they form one pair, and the other is an off-chain pair $A\subset B$ with $i,k\in J(A)\cap J(B)$. With one, $C_i$, it pairs with an off-chain set, and the other pair is an off-chain pair $A\subset B$ with $i\in J(A)\cap J(B)$. With none, two off-chain pairs with no comparabilities between them are needed. The family $\F_n(Q_0)$ has no off-chain pair. In $\F_n(Q_2)$ the two pairs share $123467$, and $J(23)=\{1,2\}$, $J(134)=\{2,3\}$, $J(123467)=\{5,6\}$, so both pairs have disjoint index sets.

\emph{Saturation.} For $n=7$, Appendix~\ref{app:wit} lists a witness for each of the $114$ missing sets. Let $n>7$, $X$ missing and $m=\max X$. If $m\le7$ the witness for $n=7$ applies. If $m\ge8$, then $X$ together with the following triple induces $2C_2$:
\begin{center}\begin{tabular}{ll}\toprule case&triple\\\midrule
$C_{m-2}\not\subset X$&$C_{m-2},\ C_{m-1},\ \{m\}$\\
$C_{m-2}\subset X$, $m-1\notin X$, $m\ge9$&$\{m-1\},\ C_{m-1},\ \{m\}$\\
$C_6\subset X$, $7\notin X$, $m=8$, for $Q_0$&$347,\ C_7,\ \{8\}$\\
$C_6\subset X$, $7\notin X$, $m=8$, for $Q_2$&$57,\ C_7,\ \{8\}$\\\bottomrule\end{tabular}\end{center}
Otherwise $X=C_m$, which is not missing.
\end{proof}

\section{Further results and open problems}\label{sec:further}
\subsection{One comparable pair}
\begin{proposition} For $n=7,8$ no induced-$2C_2$-saturated family contains $\C$, has at most $n-1$ off-chain members, no off-chain shackle and exactly one off-chain comparable pair.\end{proposition}
This is by the search of Section~\ref{sec:search} with budget $n-1$, the shackles placed in $E$ at the start (a set preserved by $\sigma$) and every node with more than two off-chain comparable pairs cut (adding sets never removes a pair). The search does not stop at the first solution:
\begin{center}\begin{tabular}{cccccc}\toprule $n$&budget&nodes&0 pairs&1 pair&2 pairs\\\midrule 7&6&59{,}641&224&0&8\\8&7&4{,}444{,}109&1708&0&75\\\bottomrule\end{tabular}\end{center}
The last three columns count the distinct families reported (representatives under the symmetry reduction, not necessarily one per orbit).

\subsection{The antichain case}
\begin{proposition}\label{anti} Let $\F=\C\cup\A$ with $\A$ an antichain of off-chain sets. Then $\F$ is induced-$2C_2$-free, and is saturated if and only if every off-chain $X\notin\A$ has $W\in\A$ comparable with $X$ such that $|J(X)\cap J(W)|\ge2$, or there are $t\in J(X)\cap J(W)$ and $B\in\A$ with $B\parallel X$, $t\notin J(B)$.\end{proposition}
\begin{proof} Comparable pairs in $\F$ involve a chain set, and chain sets are pairwise comparable, so $\F$ is free. In a copy containing a new set $X$, let $W$ be its partner. If $W$ were a chain set, the other pair would be an off-chain comparable pair or contain a chain set incomparable with $W$, both impossible; so $W\in\A$. The other pair is two chain sets $C_t,C_u$ with $t,u\in J(X)\cap J(W)$, or $C_t$ and $B\in\A$ with $t\in J(X)\cap J(W)$, $B\parallel X$, $t\notin J(B)$. The converse is immediate.\end{proof}

\subsection{Open problems}
The equality $\sat=2n$ is open for $n\ge11$.
\begin{question} In the setting of Proposition~\ref{anti}, must a saturated $\F$ have $|\A|\ge n-1$?\end{question}
Theorem~\ref{lower} gives $|\A|\ge\lceil n/2\rceil$ and Theorem~\ref{main} gives an affirmative answer for $n\le10$.
\begin{conjecture} In a saturated family containing $\C$, give each off-chain member one point if it is a shackle, plus half a point for each missing shackle whose witnesses include it. The average over off-chain members is at most $3/2$.\end{conjecture}
Since each missing shackle has at least two off-chain witnesses, this would give $\sat\ge(5n+1)/3$. Randomised searches for $n\le9$ found no counterexample.

\subsection*{Code} The programs, logs, the $n=9$ SAT log, the $n=10$ job list with checksums and a script checking that job list are provided as ancillary files (Appendix~\ref{app:files}).

\appendix
\section{Files and reproduction}\label{app:files}
\begin{center}\small\begin{tabular}{ll}\toprule file&role\\\midrule
\texttt{sat\_par.cpp}, \texttt{run10.sh}&search of Section~\ref{sec:search}, $n=9$ check and $n=10$ run\\
\texttt{nosym.cpp}&search without the symmetry reduction\\
\texttt{one.cpp}&search with one off-chain comparable pair\\
\texttt{done\_n10\_K8\_J3000.txt}, \texttt{check\_jobs.py}&job list for $n=10$ and its check\\
\texttt{check9.txt}, \texttt{control10.txt}, \texttt{result10.txt}&result lines of the runs\\
\texttt{sat\_check.py}, \texttt{sat9.log}, \texttt{sat\_n8.log}&SAT encoding and logs\\
\texttt{export\_cnf.py}, \texttt{certify.sh}, \texttt{certificates.log}&DRAT certificates\\
\texttt{repro.log}, \texttt{one.log}&re-runs for $n\le8$\\
\texttt{role\_check.py}&test of Lemma~\ref{four}\\
\texttt{s6.py}, \texttt{witness.py}&checks of Theorem~\ref{fam}\\\bottomrule\end{tabular}\end{center}
The $n=10$ job list has $3000$ lines, one per job, with node counts summing to $13{,}164{,}242{,}428$. Its SHA-256 checksum is recorded in \texttt{SHA256.txt}. A complete re-run is \texttt{sh run10.sh}.

\section{Witnesses for \texorpdfstring{$n=7$}{n=7}}\label{app:wit}
In each entry the first set is the partner of the missing set $X$ (comparable with $X$) and the two sets after the semicolon form the other pair. All entries were generated and checked by \texttt{witness.py}.
\input{witness.tex}

\section*{Funding}
This research did not receive any specific grant from funding agencies in the public, commercial, or not-for-profit sectors.

\section*{Declaration of competing interest}
The author declares that he has no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\section*{Data and code availability}
The programs, logs, checksums and the scripts that generate and verify the DRAT certificates are provided as supplementary files. The certificate files themselves are not included because of their size; their checksums are recorded in \texttt{certificates.log}.

\section*{CRediT authorship contribution statement}
\textbf{Shivam Prasad Raut:} Conceptualization, Methodology, Software, Validation, Formal analysis, Investigation, Writing -- original draft, Writing -- review \& editing.

\section*{Declaration of generative AI and AI-assisted technologies in the writing process}
I formulated the research direction, designed and directed the computational framework, audited the search for completeness and symmetry edge cases, carried out the exhaustive computations, and verified every proof step, log, and certificate independently. I used Google Scholar and Bohrium AI for literature search and research study, and Claude (Anthropic) and DeepSeek to assist with implementing the C++ branch-and-bound solvers, exploring proof steps, developing Python scripts, and drafting parts of the text. I reviewed and edited all content as needed and take full responsibility for the publication.

\end{document}

%% file: witness.tex
\begingroup\scriptsize\begin{longtable}{ll@{\qquad}ll@{\qquad}ll}
\caption{Witnesses for $\F_7(Q_0)$: missing set $X$, then the partner of $X$ and the other pair.}\label{tab:Q0}\\\toprule $X$&witness&$X$&witness&$X$&witness\\\midrule\endfirsthead\toprule $X$&witness&$X$&witness&$X$&witness\\\midrule\endhead\bottomrule\endfoot
$2$ & $234;\ C_{1}\subset 1345$ & $12346$ & $46;\ 1345\subset C_{5}$ & $12357$ & $123567;\ C_{4}\subset C_{5}$\\
$3$ & $234;\ C_{1}\subset C_{2}$ & $56$ & $123567;\ C_{4}\subset C_{5}$ & $457$ & $12457;\ C_{3}\subset C_{4}$\\
$13$ & $1345;\ C_{2}\subset 12457$ & $156$ & $123567;\ C_{4}\subset C_{5}$ & $1457$ & $12457;\ C_{3}\subset C_{4}$\\
$23$ & $234;\ C_{1}\subset C_{2}$ & $256$ & $123567;\ C_{4}\subset C_{5}$ & $2457$ & $12457;\ C_{3}\subset C_{4}$\\
$4$ & $234;\ C_{1}\subset C_{2}$ & $1256$ & $123567;\ C_{4}\subset C_{5}$ & $3457$ & $347;\ C_{1}\subset C_{2}$\\
$14$ & $1345;\ C_{2}\subset C_{3}$ & $356$ & $123567;\ C_{4}\subset C_{5}$ & $13457$ & $1345;\ C_{2}\subset C_{3}$\\
$24$ & $234;\ C_{1}\subset C_{2}$ & $1356$ & $123567;\ C_{4}\subset C_{5}$ & $23457$ & $234;\ C_{1}\subset C_{2}$\\
$124$ & $12457;\ C_{3}\subset 123567$ & $2356$ & $123567;\ C_{4}\subset C_{5}$ & $123457$ & $12457;\ 46\subset C_{6}$\\
$34$ & $234;\ C_{1}\subset C_{2}$ & $12356$ & $123567;\ C_{4}\subset C_{5}$ & $67$ & $123567;\ C_{4}\subset C_{5}$\\
$134$ & $1345;\ C_{2}\subset C_{3}$ & $456$ & $46;\ C_{1}\subset C_{2}$ & $167$ & $123567;\ C_{4}\subset C_{5}$\\
$5$ & $1345;\ C_{2}\subset C_{3}$ & $1456$ & $46;\ C_{2}\subset C_{3}$ & $267$ & $123567;\ C_{4}\subset C_{5}$\\
$15$ & $1345;\ C_{2}\subset C_{3}$ & $2456$ & $46;\ C_{1}\subset C_{2}$ & $1267$ & $123567;\ C_{4}\subset C_{5}$\\
$25$ & $12457;\ C_{3}\subset C_{4}$ & $12456$ & $46;\ C_{3}\subset C_{4}$ & $367$ & $123567;\ C_{4}\subset C_{5}$\\
$125$ & $12457;\ C_{3}\subset C_{4}$ & $3456$ & $46;\ C_{1}\subset C_{2}$ & $1367$ & $123567;\ C_{4}\subset C_{5}$\\
$35$ & $1345;\ C_{2}\subset C_{3}$ & $13456$ & $1345;\ C_{2}\subset C_{3}$ & $2367$ & $123567;\ C_{4}\subset C_{5}$\\
$135$ & $1345;\ C_{2}\subset C_{3}$ & $23456$ & $234;\ C_{1}\subset C_{2}$ & $12367$ & $123567;\ C_{4}\subset C_{5}$\\
$235$ & $123567;\ 234\subset C_{4}$ & $7$ & $347;\ C_{1}\subset C_{2}$ & $467$ & $46;\ C_{1}\subset C_{2}$\\
$1235$ & $123567;\ 234\subset C_{4}$ & $17$ & $12457;\ C_{3}\subset C_{4}$ & $1467$ & $46;\ C_{2}\subset C_{3}$\\
$45$ & $1345;\ C_{2}\subset C_{3}$ & $27$ & $12457;\ C_{3}\subset C_{4}$ & $2467$ & $46;\ C_{1}\subset C_{2}$\\
$145$ & $1345;\ C_{2}\subset C_{3}$ & $127$ & $12457;\ C_{3}\subset C_{4}$ & $12467$ & $46;\ C_{3}\subset C_{4}$\\
$245$ & $12457;\ C_{3}\subset C_{4}$ & $37$ & $347;\ C_{1}\subset C_{2}$ & $3467$ & $347;\ C_{1}\subset C_{2}$\\
$1245$ & $12457;\ C_{3}\subset C_{4}$ & $137$ & $123567;\ C_{4}\subset C_{5}$ & $13467$ & $347;\ C_{2}\subset C_{3}$\\
$345$ & $1345;\ C_{2}\subset C_{3}$ & $237$ & $123567;\ C_{4}\subset C_{5}$ & $23467$ & $234;\ C_{1}\subset C_{2}$\\
$2345$ & $234;\ C_{1}\subset C_{2}$ & $1237$ & $123567;\ C_{4}\subset C_{5}$ & $123467$ & $347;\ C_{5}\subset C_{6}$\\
$6$ & $46;\ C_{1}\subset C_{2}$ & $47$ & $347;\ C_{1}\subset C_{2}$ & $567$ & $123567;\ C_{4}\subset C_{5}$\\
$16$ & $123567;\ C_{4}\subset C_{5}$ & $147$ & $12457;\ C_{3}\subset C_{4}$ & $1567$ & $123567;\ C_{4}\subset C_{5}$\\
$26$ & $123567;\ C_{4}\subset C_{5}$ & $247$ & $12457;\ C_{3}\subset C_{4}$ & $2567$ & $123567;\ C_{4}\subset C_{5}$\\
$126$ & $123567;\ C_{4}\subset C_{5}$ & $1247$ & $12457;\ C_{3}\subset C_{4}$ & $12567$ & $123567;\ C_{4}\subset C_{5}$\\
$36$ & $123567;\ C_{4}\subset C_{5}$ & $1347$ & $347;\ C_{2}\subset C_{3}$ & $3567$ & $123567;\ C_{4}\subset C_{5}$\\
$136$ & $123567;\ C_{4}\subset C_{5}$ & $2347$ & $234;\ C_{1}\subset C_{2}$ & $13567$ & $123567;\ C_{4}\subset C_{5}$\\
$236$ & $123567;\ C_{4}\subset C_{5}$ & $12347$ & $347;\ C_{5}\subset C_{6}$ & $23567$ & $123567;\ C_{4}\subset C_{5}$\\
$1236$ & $123567;\ C_{4}\subset C_{5}$ & $57$ & $12457;\ C_{3}\subset C_{4}$ & $4567$ & $46;\ C_{1}\subset C_{2}$\\
$146$ & $46;\ C_{2}\subset C_{3}$ & $157$ & $12457;\ C_{3}\subset C_{4}$ & $14567$ & $46;\ C_{2}\subset C_{3}$\\
$246$ & $46;\ C_{1}\subset C_{2}$ & $257$ & $12457;\ C_{3}\subset C_{4}$ & $24567$ & $46;\ C_{1}\subset C_{2}$\\
$1246$ & $46;\ C_{3}\subset C_{4}$ & $1257$ & $12457;\ C_{3}\subset C_{4}$ & $124567$ & $12457;\ C_{3}\subset C_{4}$\\
$346$ & $46;\ C_{1}\subset C_{2}$ & $357$ & $123567;\ C_{4}\subset C_{5}$ & $34567$ & $347;\ C_{1}\subset C_{2}$\\
$1346$ & $46;\ C_{2}\subset C_{3}$ & $1357$ & $123567;\ C_{4}\subset C_{5}$ & $134567$ & $1345;\ C_{2}\subset C_{3}$\\
$2346$ & $234;\ C_{1}\subset C_{2}$ & $2357$ & $123567;\ C_{4}\subset C_{5}$ & $234567$ & $234;\ C_{1}\subset C_{2}$\\
\end{longtable}\endgroup
\begingroup\scriptsize\begin{longtable}{ll@{\qquad}ll@{\qquad}ll}
\caption{Witnesses for $\F_7(Q_2)$: missing set $X$, then the partner of $X$ and the other pair.}\label{tab:Q2}\\\toprule $X$&witness&$X$&witness&$X$&witness\\\midrule\endfirsthead\toprule $X$&witness&$X$&witness&$X$&witness\\\midrule\endhead\bottomrule\endfoot
$2$ & $23;\ C_{1}\subset 134$ & $12346$ & $123467;\ 35\subset C_{5}$ & $457$ & $57;\ C_{1}\subset C_{2}$\\
$3$ & $23;\ C_{1}\subset C_{2}$ & $56$ & $12456;\ C_{3}\subset C_{4}$ & $1457$ & $57;\ C_{2}\subset C_{3}$\\
$13$ & $134;\ C_{2}\subset 12456$ & $156$ & $12456;\ C_{3}\subset C_{4}$ & $2457$ & $57;\ C_{1}\subset C_{2}$\\
$4$ & $134;\ C_{2}\subset C_{3}$ & $256$ & $12456;\ C_{3}\subset C_{4}$ & $12457$ & $57;\ C_{3}\subset C_{4}$\\
$14$ & $134;\ C_{2}\subset C_{3}$ & $1256$ & $12456;\ C_{3}\subset C_{4}$ & $3457$ & $35;\ C_{1}\subset C_{2}$\\
$24$ & $12456;\ 23\subset C_{3}$ & $356$ & $35;\ C_{1}\subset C_{2}$ & $13457$ & $134;\ C_{2}\subset C_{3}$\\
$124$ & $12456;\ 23\subset C_{3}$ & $1356$ & $35;\ C_{2}\subset C_{3}$ & $23457$ & $23;\ C_{1}\subset C_{2}$\\
$34$ & $134;\ C_{2}\subset C_{3}$ & $2356$ & $23;\ C_{1}\subset C_{2}$ & $123457$ & $57;\ 12456\subset C_{6}$\\
$234$ & $23;\ C_{1}\subset C_{2}$ & $12356$ & $35;\ 134\subset C_{4}$ & $67$ & $123467;\ C_{5}\subset C_{6}$\\
$5$ & $35;\ C_{1}\subset C_{2}$ & $456$ & $12456;\ C_{3}\subset C_{4}$ & $167$ & $123467;\ C_{5}\subset C_{6}$\\
$15$ & $12456;\ C_{3}\subset C_{4}$ & $1456$ & $12456;\ C_{3}\subset C_{4}$ & $267$ & $123467;\ C_{5}\subset C_{6}$\\
$25$ & $12456;\ C_{3}\subset C_{4}$ & $2456$ & $12456;\ C_{3}\subset C_{4}$ & $1267$ & $123467;\ C_{5}\subset C_{6}$\\
$125$ & $12456;\ C_{3}\subset C_{4}$ & $3456$ & $35;\ C_{1}\subset C_{2}$ & $367$ & $123467;\ C_{5}\subset C_{6}$\\
$135$ & $35;\ C_{2}\subset C_{3}$ & $13456$ & $134;\ C_{2}\subset C_{3}$ & $1367$ & $123467;\ C_{5}\subset C_{6}$\\
$235$ & $23;\ C_{1}\subset C_{2}$ & $23456$ & $23;\ C_{1}\subset C_{2}$ & $2367$ & $23;\ C_{1}\subset C_{2}$\\
$1235$ & $35;\ 134\subset C_{4}$ & $7$ & $57;\ C_{1}\subset C_{2}$ & $12367$ & $123467;\ C_{5}\subset C_{6}$\\
$45$ & $12456;\ C_{3}\subset C_{4}$ & $17$ & $123467;\ C_{5}\subset C_{6}$ & $467$ & $123467;\ C_{5}\subset C_{6}$\\
$145$ & $12456;\ C_{3}\subset C_{4}$ & $27$ & $123467;\ C_{5}\subset C_{6}$ & $1467$ & $123467;\ C_{5}\subset C_{6}$\\
$245$ & $12456;\ C_{3}\subset C_{4}$ & $127$ & $123467;\ C_{5}\subset C_{6}$ & $2467$ & $123467;\ C_{5}\subset C_{6}$\\
$1245$ & $12456;\ C_{3}\subset C_{4}$ & $37$ & $123467;\ C_{5}\subset C_{6}$ & $12467$ & $123467;\ C_{5}\subset C_{6}$\\
$345$ & $35;\ C_{1}\subset C_{2}$ & $137$ & $123467;\ C_{5}\subset C_{6}$ & $3467$ & $123467;\ C_{5}\subset C_{6}$\\
$1345$ & $134;\ C_{2}\subset C_{3}$ & $237$ & $23;\ C_{1}\subset C_{2}$ & $13467$ & $134;\ C_{2}\subset C_{3}$\\
$2345$ & $23;\ C_{1}\subset C_{2}$ & $1237$ & $123467;\ C_{5}\subset C_{6}$ & $23467$ & $23;\ C_{1}\subset C_{2}$\\
$6$ & $12456;\ C_{3}\subset C_{4}$ & $47$ & $123467;\ C_{5}\subset C_{6}$ & $567$ & $57;\ C_{1}\subset C_{2}$\\
$16$ & $12456;\ C_{3}\subset C_{4}$ & $147$ & $123467;\ C_{5}\subset C_{6}$ & $1567$ & $57;\ C_{2}\subset C_{3}$\\
$26$ & $12456;\ C_{3}\subset C_{4}$ & $247$ & $123467;\ C_{5}\subset C_{6}$ & $2567$ & $57;\ C_{1}\subset C_{2}$\\
$126$ & $12456;\ C_{3}\subset C_{4}$ & $1247$ & $123467;\ C_{5}\subset C_{6}$ & $12567$ & $57;\ C_{3}\subset C_{4}$\\
$36$ & $123467;\ 35\subset C_{5}$ & $347$ & $123467;\ C_{5}\subset C_{6}$ & $3567$ & $35;\ C_{1}\subset C_{2}$\\
$136$ & $123467;\ 35\subset C_{5}$ & $1347$ & $134;\ C_{2}\subset C_{3}$ & $13567$ & $35;\ C_{2}\subset C_{3}$\\
$236$ & $23;\ C_{1}\subset C_{2}$ & $2347$ & $23;\ C_{1}\subset C_{2}$ & $23567$ & $23;\ C_{1}\subset C_{2}$\\
$1236$ & $123467;\ 35\subset C_{5}$ & $12347$ & $123467;\ C_{5}\subset C_{6}$ & $123567$ & $57;\ C_{4}\subset C_{5}$\\
$46$ & $12456;\ C_{3}\subset C_{4}$ & $157$ & $57;\ C_{2}\subset C_{3}$ & $4567$ & $57;\ C_{1}\subset C_{2}$\\
$146$ & $12456;\ C_{3}\subset C_{4}$ & $257$ & $57;\ C_{1}\subset C_{2}$ & $14567$ & $57;\ C_{2}\subset C_{3}$\\
$246$ & $12456;\ C_{3}\subset C_{4}$ & $1257$ & $57;\ C_{3}\subset C_{4}$ & $24567$ & $57;\ C_{1}\subset C_{2}$\\
$1246$ & $12456;\ C_{3}\subset C_{4}$ & $357$ & $35;\ C_{1}\subset C_{2}$ & $124567$ & $12456;\ C_{3}\subset C_{4}$\\
$346$ & $123467;\ 35\subset C_{5}$ & $1357$ & $35;\ C_{2}\subset C_{3}$ & $34567$ & $35;\ C_{1}\subset C_{2}$\\
$1346$ & $134;\ C_{2}\subset C_{3}$ & $2357$ & $23;\ C_{1}\subset C_{2}$ & $134567$ & $134;\ C_{2}\subset C_{3}$\\
$2346$ & $23;\ C_{1}\subset C_{2}$ & $12357$ & $57;\ C_{4}\subset C_{5}$ & $234567$ & $23;\ C_{1}\subset C_{2}$\\
\end{longtable}\endgroup

%% file: JCTA_paper.bbl
\begin{thebibliography}{99}
\bibitem{BGIJ} P. Bastide, C. Groenland, M.-R. Ivan and T. Johnston, A polynomial upper bound for poset saturation, \emph{European J. Combin.} (2024), 103970.
\bibitem{BGJJ} P. Bastide, C. Groenland, H. Jacob and T. Johnston, Exact antichain saturation numbers via a generalisation of a result of Lehman--Ron, \emph{Comb. Theory} 4(1) (2024), \#11.
\bibitem{EHM} P. Erd\H{o}s, A. Hajnal and J. W. Moon, A problem in graph theory, \emph{Amer. Math. Monthly} 71 (1964), 1107--1110.
\bibitem{FKKMRSS} M. Ferrara, B. Kay, L. Kramer, R. R. Martin, B. Reiniger, H. C. Smith and E. Sullivan, The saturation number of induced subposets of the Boolean lattice, \emph{Discrete Math.} 340 (2017), 2479--2487.
\bibitem{FPST} A. Freschi, S. Piga, M. Sharifzadeh and A. Treglown, The induced saturation problem for posets, \emph{Comb. Theory} 3(3) (2023), \#9.
\bibitem{GKLPPP} D. Gerbner, B. Keszegh, N. Lemons, C. Palmer, D. P\'alv\"olgyi and B. Patk\'os, Saturating Sperner families, \emph{Graphs Combin.} 29 (2013), 1355--1364.
\bibitem{PySAT} A. Ignatiev, A. Morgado and J. Marques-Silva, PySAT: a Python toolkit for prototyping with SAT oracles, in \emph{SAT 2018}, 428--437.
\bibitem{Ivan} M.-R. Ivan, Saturation for the butterfly poset, \emph{Mathematika} 66 (2020), 806--817.
\bibitem{KLMPP} B. Keszegh, N. Lemons, R. R. Martin, D. P\'alv\"olgyi and B. Patk\'os, Induced and non-induced poset saturation problems, \emph{J. Combin. Theory Ser. A} 184 (2021), 105497.
\bibitem{Liu} D. Liu, Induced saturation for complete bipartite posets, \emph{Discrete Math.} 348 (2025), 114462.
\enlargethispage{5\baselineskip}
\bibitem{MSW} R. R. Martin, H. C. Smith and S. Walker, Improved bounds for induced poset saturation, \emph{Electron. J. Combin.} 27(2) (2020), P2.31.
\bibitem{MV} R. R. Martin and N. Veldt, Induced saturation of the poset $2C_2$, \emph{Ann. Comb.} (2025), doi:10.1007/s00026-025-00764-z; arXiv:2408.14648.
\bibitem{MNS} N. Morrison, J. A. Noel and A. Scott, On saturated $k$-Sperner systems, \emph{Electron. J. Combin.} 21(3) (2014), P3.22.
\bibitem{Sinz} C. Sinz, Towards an optimal CNF encoding of Boolean cardinality constraints, in \emph{CP 2005}, 827--831.
\bibitem{drat} N. Wetzler, M. J. H. Heule and W. A. Hunt Jr., DRAT-trim: efficient checking and trimming using expressive clausal proofs, in \emph{SAT 2014}, 422--429.
\end{thebibliography}
